\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}

\title{The reciprocal law for random assignment failures}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}
\hypersetup{pdftitle={The reciprocal law for random assignment failures},pdfauthor={Jack Kenter},
  pdfkeywords={random assignment, sensitivity, matching repair, regular variation}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ep}{\mathrm e}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\rv}{\mathop{\longrightarrow}\limits^{\pr}}
\newcommand{\goL}{\xrightarrow{\;L^1\;}}
\newcommand{\Cout}{C^{\mathrm{out}}}
\newcommand{\Cin}{C^{\mathrm{in}}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}}

\begin{document}
\begin{abstract}
What does it cost to lose several matches in a minimum-cost assignment? One swap may repair two failures, so adding separate repair costs can count it twice. We prove that these costs nearly add for sparse random failures. Take an $n$ by $n$ matrix of independent nonnegative costs. Suppose their common distribution function varies regularly at zero with exponent $\alpha>0$. Forbid $k=o(n)$ winning pairs uniformly without replacement. On the same matrix the joint increase differs from the sum of the separate increases by $o(ks_n)$ in probability, uniformly over prefixes, where $s_n$ is the $1/n$ cost quantile. If $k\to\infty$, the relative increase is asymptotic in probability to $(k/n)/\alpha$. For fixed $k$, the conditional law of the increments in units of $s_n$, given the matrix, converges weakly in probability to a product law. The proof tracks how other failures shift the price at which a match ceases to be optimal.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:1}

\subsection{Two failures, one swap}
Two workers each have a job. Each match costs one dollar. If either match fails, the workers must swap jobs at two dollars apiece. The bill rises from two dollars to four. Call the extra cost of a single failure its \emph{quote}. Each match has a two-dollar quote.

Now both matches fail at once. Adding the quotes predicts an increase of four dollars. The actual increase is two. One swap repairs both failures, and the quotes count it twice (Figure~\ref{fig:swap}).

Now imagine many workers. If the number of random failures grows but their fraction tends to zero, we can predict the percentage increase in the bill. For exponential costs it is approximately the percentage of matches lost. For example, if $\sqrt n$ of $n$ matches fail, the extra bill is about $1/\sqrt n$ of the original bill. More generally, divide that percentage by $\alpha$, an exponent measuring how rare low prices are.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  w/.style={circle,draw,thick,minimum size=5.2mm,inner sep=0pt,font=\small},
  j/.style={rectangle,draw,thick,minimum size=5mm,inner sep=0pt,font=\small},
  used/.style={line width=1.5pt},
  lost/.style={densely dotted,line width=.8pt,black!65},
  price/.style={fill=white,inner sep=1.2pt,font=\small},
  cross/.style={font=\large\bfseries,text=red!65!black,inner sep=0pt}]
 \foreach \s/\ttl in {0/{Before},4.05/{Match 1 fails},8.1/{Match 2 fails},12.15/{Both fail}}{
  \begin{scope}[xshift=\s cm]
   \node[font=\small\bfseries] at (1.15,2.45) {\ttl};
   \node[w] (w1) at (0,1.6) {1};\node[w] (w2) at (0,0) {2};
   \node[j] (j1) at (2.3,1.6) {1};\node[j] (j2) at (2.3,0) {2};
   \coordinate (a1) at (w1.east);\coordinate (b1) at (j1.west);
   \coordinate (a2) at (w2.east);\coordinate (b2) at (j2.west);
  \end{scope}
  \ifdim\s pt=0pt
   \draw[used] (a1)--node[price]{\$1}(b1);\draw[used] (a2)--node[price]{\$1}(b2);
  \else
   \draw[used] (a1)--node[price,pos=.25]{\$2}(b2);\draw[used] (a2)--node[price,pos=.25]{\$2}(b1);
  \fi}
 % failed matches
 \draw[lost] (4.05+.27,1.6)--node[cross]{$\times$}(4.05+2.04,1.6);
 \draw[lost] (8.1+.27,0)--node[cross]{$\times$}(8.1+2.04,0);
 \draw[lost] (12.15+.27,1.6)--node[cross]{$\times$}(12.15+2.04,1.6);
 \draw[lost] (12.15+.27,0)--node[cross]{$\times$}(12.15+2.04,0);
 \node[font=\small] at (1.15,-.62) {bill \$2};
 \node[font=\small] at (5.2,-.62) {bill \$4, extra \$2};
 \node[font=\small] at (9.25,-.62) {bill \$4, extra \$2};
 \node[font=\small] at (13.3,-.62) {bill \$4, extra \$2};
 \draw[decorate,decoration={brace,mirror,amplitude=5pt}] (3.95,-.95)--(10.5,-.95);
 \node[font=\small] at (7.22,-1.4) {sum of the two separate quotes: \$4};
 \node[font=\small] at (13.3,-1.4) {one joint repair: \$2};
\end{tikzpicture}
\caption{Workers are circles and jobs are squares. Solid lines are the matches in use, with their costs. A dotted line marked $\times$ is an original match that has failed. Either failure alone forces the swap, so each has a quote of two dollars. Both failures together force the same swap, once.}
\label{fig:swap}
\end{figure}

\noindent\begin{minipage}{\linewidth}
\textbf{When the quotes are too low.} In the matrix
\[
 \begin{pmatrix}1&1&1\\1&1&3\\1&3&1\end{pmatrix}
\]
choose the diagonal as our cheapest assignment (total cost~3). If the match in row~2 fails, rows 1 and~2 swap columns at no extra cost. If the match in row~3 fails, rows 1 and~3 swap at no extra cost. If both fail, row~1 cannot help both, and the cheapest total is~5. Both quotes are zero, yet the joint increase is two.
\end{minipage}

So a list of separate quotes can count one repair twice, or promise one helper to two failures. With random costs and randomly chosen failures both errors can still occur. Our first theorem says that in total they are negligible. The second prices the total.

\subsection{The random model and the results}\label{sec:model}
Let $W=(W_e)$ be an $n\times n$ matrix of independent, identically distributed costs, nonnegative and almost surely finite. The index $e=(i,j)$ is a cell, or a possible pair of row $i$ with column $j$. Let $F$ be the common distribution function. We assume that $F(s)>0$ for every $s>0$ and that, for some $\alpha>0$,
\begin{equation}\label{eq:1}
 \lim_{s\downarrow0}\frac{F(sx)}{F(s)}=x^\alpha\quad(x>0),
 \qquad\text{and put}\quad
 s_n=\inf\{s:F(s)\ge 1/n\}.
\end{equation}
The exponent $\alpha$ measures how fast cheap offers disappear. For small $s$, halving the budget $s$ divides the chance of an offer within budget by about $2^\alpha$. Exponential and uniform costs have $\alpha=1$. The sum of two independent exponentials has $\alpha=2$, and the square of an exponential has $\alpha=1/2$. The quantile $s_n$ is the scale of the smallest of $n$ offers. Condition \eqref{eq:1} includes $F(s)\sim as^\alpha$ with $a>0$. Atoms are allowed, and nothing is assumed about large costs.

An assignment uses one cell in each row and each column. Its cost is the sum of its $n$ entries. Let $C_n$ be the minimum cost and let $\sigma$ be a minimum assignment, chosen by any measurable rule if there are ties. Order the rows uniformly at random, independently of the matrix and any tie-breaking randomness. Write $e_1,\ldots,e_n$ for their pairs in $\sigma$ in that order. The first $k$ pairs on the list fail, a uniform sample without replacement. For each $j\le k$ we compare two numbers, both computed from the same matrix:
\begin{align*}
 D_j&=\min\{\cost(\pi):\pi\text{ avoids }e_1,\ldots,e_j\}-C_n
 &&\text{(the joint increase after $j$ failures)},\\
 A_j&=\sum_{i=1}^{j}\Delta_{e_i},\quad
 \Delta_e=\min\{\cost(\pi):\pi\text{ avoids }e\}-C_n
 &&\text{(the sum of the separate quotes)}.
\end{align*}
For $D_j$ everything may be rearranged after the $j$ pairs are forbidden together. For $A_j$ each failure is priced as if it were the only one. Put $D_0=A_0=0$.

The results are limits as $n\to\infty$. The number of failures $k$ may depend on $n$, and $k=o(n)$ means $k/n\to0$. An arrow marked $\pr$ is convergence in probability: when $n$ is large, the two sides are close with probability near one.

\begin{theorem}[Additivity on the same matrix]\label{thm:A}
For every deterministic $1\le k=o(n)$, even bounded $k$,
\[
 \frac{\max_{0\le j\le k}|D_j-A_j|}{k s_n}\ \rv\ 0 .
\]
\end{theorem}

Every prefix of the list, that is, the first $j$ failures for each $j\le k$, is measured on the scale $ks_n$ of the full list. The theorem controls the running total. It does not say that a short prefix is accurate relative to its own smaller cost.

\begin{theorem}[The reciprocal law]\label{thm:B}
There is a constant $c_\alpha>0$, depending only on $\alpha$, such that for every deterministic $k\to\infty$ with $k=o(n)$ and $p=k/n$,
\[
 \frac{C_n}{n s_n}\ \rv\ c_\alpha,\qquad
 \frac{D_k}{k s_n}\ \rv\ \frac{c_\alpha}{\alpha},\qquad
 \frac{D_k}{p\,C_n}\ \rv\ \frac1\alpha .
\]
If $\E W_e^r<\infty$ for some $r>0$, the limits in Theorems~\ref{thm:A} and~\ref{thm:B} also hold in $L^1$, that is, in mean absolute error, and the mean of $D_k/(ks_n)$ tends to $c_\alpha/\alpha$ even for bounded $k$.
\end{theorem}

The last limit in probability is the reciprocal law. The bill it predicts is the increase in the \emph{total} cost: losing a small fraction $p$ of the matches raises $C_n$ by the fraction $p/\alpha$, to leading order. The number of failures has to grow for this. For fixed $k$ the increase in units of $s_n$ has a nonconstant limit, as the next theorem shows.

\begin{theorem}[A fixed number of failures]\label{thm:C}
Fix $m\ge1$. The conditional law of $\big((D_j-D_{j-1})/s_n\big)_{j=1}^m$ given the matrix converges weakly in probability to the law of $m$ independent copies of a nonconstant random variable $G$, defined in Section~\ref{sec:6}, whose law depends only on $\alpha$. That is, the conditional expectation of each bounded Lipschitz test function converges in probability to its expectation under the product law.
\end{theorem}

Once the matrix is known, and any ties are settled, the only randomness left is which pairs fail. Theorem~\ref{thm:C} says that successive increases then behave like independent draws from one fixed law.
Here we sample \emph{winning} edges after seeing the prices. For
perturbations of edges specified before the costs are drawn, see Light
\cite[Theorems~9.1--9.2]{Light} and the comparison below.

\lead{Exponential costs.} For rate-one exponentials, $\alpha=1$, $s_n\sim1/n$, $c_1=\pi^2/6$ and $\pr(G>x)=x/(\ep^x-1)$ for $x>0$. For $k=\lfloor\sqrt n\rfloor$ the example on page one therefore gives $\sqrt n\,D_k\rv\pi^2/6$.

\lead{What the small examples do and do not show.} In the last panel of Figure~\ref{fig:swap} every match fails. The theorems concern uniformly sampled failures that form a vanishing fraction of a growing matrix. Shared repairs and competition for helpers may still occur; we control the net error. The theorems give no error bound for a given $n$ and do not certify every individual quote on a growing list. They say nothing about failures picked by an adversary, about a positive fraction of failures, or about how many workers change jobs.

\subsection{Why the reciprocal?}\label{sec:why}
The law comes from looking at one price. Fix a cell $e$ and all the other prices. Let $\Cout$ be the cheapest total that avoids $e$, and let $\Cin$ be the cheapest total of the \emph{other} $n-1$ pairs in an assignment through $e$. If $e$ costs $x$, the minimum is $\min(\Cout,\Cin+x)$. So $e$ is used while $x$ is below the threshold $H=\Cout-\Cin$. When $e$ is used we pay $x$ for it. If it then fails, the total rises to $\Cout$, an increase of $H-x$. The price paid and the price of losing the pair add up to the threshold (Figure~\ref{fig:split}, left).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=2mm]}]
 % left panel: minimum as a function of one price
 \draw[->] (0,0)--(7.0,0); \node[below,font=\small] at (6.05,-.02) {price of $e$};
 \draw[->] (0,0)--(0,3.75) node[above,font=\small]{minimum total cost};
 \draw[line width=1.4pt] (0,.8)--(4.2,3.0)--(6.7,3.0);
 \draw[dashed,black!55] (0,3.0)--(4.2,3.0);
 \node[left,font=\small] at (0,.8) {$\Cin$};
 \node[left,font=\small] at (0,3.0) {$\Cout$};
 \draw[dashed,black!55] (4.2,0)--(4.2,3.0);
 \draw[dashed,black!55] (1.9,0)--(1.9,1.795);
 \fill (1.9,1.795) circle (2pt);
 \draw[<->] (1.9,1.88)--(1.9,2.96);
 \node[right,font=\small,align=left] at (1.92,2.62) {$H-x$};
 \node[below,font=\small] at (1.9,-.02) {$x$};
 \node[below,font=\small] at (4.2,-.02) {$H$};
 \node[font=\small] at (5.55,3.28) {$e$ not used};
 \node[font=\small,rotate=27.6] at (2.95,2.02) {$e$ used};
 \fill[black!55] (0,-.72) rectangle (1.9,-.5);
 \draw (1.9,-.72) rectangle (4.2,-.5);
 \node[below,font=\small] at (.95,-.74) {paid};
 \node[below,font=\small] at (3.05,-.74) {extra if $e$ fails};
 % right panel: mean split
 \begin{scope}[xshift=8.35cm]
  \node[font=\small] at (3.3,3.55) {mean split of $H$ in the limit};
  \foreach \y/\lab/\s/\pa/\lo in {2.55/{$\alpha=1/2$}/{.3333}/{1/3}/{2/3},1.45/{$\alpha=1$}/{.5}/{1/2}/{1/2},.35/{$\alpha=3$}/{.75}/{3/4}/{1/4}}{
   \node[font=\small,anchor=east] at (1.12,\y+.25) {\lab};
   \fill[black!55] (1.2,\y) rectangle (1.2+4.2*\s,\y+.5);
   \draw (1.2,\y) rectangle (5.4,\y+.5);
   \node[text=white,font=\small] at (1.2+2.1*\s,\y+.25) {\pa};
   \node[font=\small] at (3.3+2.1*\s,\y+.25) {\lo};
  }
  \node[font=\small,anchor=west] at (1.2,-.1) {paid};
  \node[font=\small,anchor=east] at (5.4,-.1) {extra on failure};
  \node[font=\small] at (3.3,-.74) {ratio extra : paid $=1/\alpha$};
 \end{scope}
\end{tikzpicture}
\caption{Left: the minimum cost as a function of the price $x$ of one cell $e$, all other prices held fixed. The threshold $H$ is set by the other prices. A used cell costs $x$ to keep and a further $H-x$ to lose. Right: average shares of the threshold, $\alpha/(1+\alpha)$ paid and $1/(1+\alpha)$ lost on failure, when low prices follow the exponent $\alpha$.}
\label{fig:split}
\end{figure}

The other prices determine $H$ independently of $x$. Below $H$ every optimum uses the pair; at equality there is a tie. Section~\ref{sec:3} controls ties. For small thresholds $h>0$, \eqref{eq:1} gives
\[
 \pr(x\le rh\mid x<h)=\frac{F(rh)}{F(h-)}\approx r^\alpha\qquad(0\le r<1).
\]
For exponential costs the share $x/H$ is therefore nearly uniform on $[0,1]$. On average about half of the threshold is paid, and about half is lost if the pair fails. So an average quote is close to an average winning price. The $n$ winning prices add up to $C_n$, and $k$ random failures cost about $k/n$ of $C_n$ on average.

In general the mean share paid tends to $\int_0^1 r\,\alpha r^{\alpha-1}\,dr=\alpha/(1+\alpha)$. The rest is $1/(1+\alpha)$, which is $1/\alpha$ times as much. When $\alpha$ is large, very low prices are rare, a winning price tends to sit just under its threshold, and little is lost when it fails. When $\alpha$ is small, many winners are bargains, and losing them is expensive (Figure~\ref{fig:split}, right).

This explains the average price of a single failure. Two things remain. The quotes have to stay correct while other failures accumulate, which is Theorem~\ref{thm:A}. And the averages have to hold over the pairs of one given matrix, which Theorems~\ref{thm:B} and~\ref{thm:C} require.

\subsection{The route of the proof}\label{sec:route}
The proof has three parts.

\lead{Additivity (Sections~\ref{sec:2}--\ref{sec:4}).} Let the failures arrive one at a time. The increase caused by an arriving failure uses its threshold at that moment, while its quote used the threshold at the start. Suppose a threshold has moved by a fixed proportion. Draw the price of that cell afresh and change nothing else. If the new price falls below the larger threshold, it has a fixed positive chance of falling between the two, and then the cell is used at one time and not at the other. So thresholds that moved often would produce optimal assignments that differ often. A stability theorem forbids this: two assignments whose expected costs exceed the minimum by a vanishing fraction agree on all but a vanishing fraction of the rows. We never show that repairs avoid one another. We show that few quotes change noticeably.

\lead{The law (Sections~\ref{sec:5}--\ref{sec:6}).} The split in Figure~\ref{fig:split} holds for one cell with the other prices fixed. A variance estimate shows that it also holds on average over the winning pairs of one matrix. Theorems~\ref{thm:B} and~\ref{thm:C} follow.

\lead{Stability (Sections~\ref{sec:7}--\ref{sec:10}).} Around a typical row, the cheap entries look like a random tree. If the stability theorem failed, the limit would carry two different matchings of the same least cost. In Figure~\ref{fig:swap} the change from one assignment to the other alternates between old and new matches and closes up after four steps. On a tree such an alternating path can never close. At every second step a new random gap would have to exceed a fixed size, and this cannot happen forever. The delicate point is that the path is found by looking at minima. Section~\ref{sec:9} checks what those choices reveal and what is still random.

Section~\ref{sec:11} removes a cutoff on large prices and treats expectations.

\subsection{Earlier work}\label{sec:earlier}
For rate-one exponential costs, Aldous \cite[Theorems~1 and~2]{Aldous} proved $\E C_n\to\pi^2/6$ and found the limit law of $n$ times the price paid by one row. The price of a \emph{single} failure is also largely classical. Chebolu, Frieze, Melsted and Sorkin study the total payment $V=C_n+\sum_{e\in\sigma}\Delta_e$ of a Vickrey auction and show $\E V\sim2\E C_n$ for unit exponentials \cite[full version, (1)--(2), Theorem~4, Section~5]{Chebolu}. Thus $n\,\E D_1=\E(V-C_n)\to\pi^2/6$. This prices the separate quotes $A_k$ in mean. It does not price the joint increase. Janson and Sorkin \cite[Theorem~8.5 and (8.3)--(8.5)]{Janson} give the power-law split of a threshold and the resulting inequality between payment and cost. Their conditional equality assumes a bridgeless matroid, and the two perfect matchings of a four-cycle, as in Figure~\ref{fig:swap}, already violate basis exchange. Their Remarks~4.1--4.2 explain the role of a payment cap that is asymptotically inactive for matching.

For exponentials there is also a short route to the law of one quote. Let $w,\Delta$ be the winning price and the quote in a fixed row. For each cell with threshold $h$, translate its price up by $y$ on $(x,h-y)$ and sum over the row. The exponential density gives $\pr(w>x,\Delta>y)=\ep^{y}\,\pr(w>x+y)$ for $x,y\ge0$. With \cite{Aldous} this yields the limit law of a single quote averaged over matrices. It does not give the conditional product law. The question here is whether the next repair on the same matrix still costs what it would have cost on its own.

For mean-one exponentials and growing $k=o(n)$, \cite[Theorem~1.1 and Proposition~2.1]{Repair} already gives $D_k/p\to\pi^2/6$ in probability and, at the end of the list, the sharper bound $n|D_k-A_k|=O(k\sqrt{k/n})$ with high probability. Here we treat general lower tails, control every prefix and identify the conditional law for fixed $k$. We do not use those exponential estimates.

Light \cite[Theorems~9.1--9.2]{Light} treats matchings and tours on
the undirected complete graph. For a fixed number of disjoint edges
specified before the costs are drawn, the limiting cost increase from
zero to bounded replacement prices is a sum of independent clipped
terms. There is also stability away from these edges. This is close
to the fixed-list question for pure power tails. Our failures are
sampled from the optimum on the bipartite graph. We ask for a law
conditional on one matrix and, for a growing list, an error bound
simultaneous over prefixes on the scale of the full list.

For the minimum cost and tree recursion beyond exponent one see
W\"astlund \cite{Wastlund}, Larsson \cite{Larsson} and Salez \cite{Salez}.
For $F(x)\sim x^\alpha$ with any $\alpha>0$, Vine
\cite[Theorems~2--3]{Vine} proves uniqueness and endogeny of the
tree recursion, and stability and an empirical edge-cost law for
near-optimal partial factors on regular graphs of growing degree.
This includes degree-one factors on $K_{n,n}$. For related work of
V\'azquez Velasco on the recursion see Vine's account
\cite[\S1.4]{Vine}. See also \cite[Theorem~2(1)]{VineBip} for the
$L^p$ cost limit on $K_{n,n}$ under a moment assumption, and
\cite[Theorem~1.2]{Nie} for stability at every quota, including zero.

For square assignment I proved stability independently of Vine and
Nie, and the empirical price law independently of Vine. My proofs
do not rely on these papers or on Light's. We allow a
nonconstant slowly varying factor in the lower tail. Atoms are
permitted here as well as in \cite{Vine,Nie}. The stability proof
adapts Aldous's invariant matching argument
\cite[Theorems~1, 2, 4, Propositions~18, 20 and Lemma~19]{Aldous}.
Lemma~\ref{lem:completion} adapts \cite[Lemma~8.1]{Kenter}, and we
prove the version we need. Compare D'Ambrosio \cite[Lemma~6]{DAmbrosio}.

\section{Cheap repairs and the threshold of one price}\label{sec:2}

This section collects two tools: a uniform bound on the cost of completing a partial assignment, and the exact version of the left panel of Figure~\ref{fig:split}.

\subsection{Units and a cutoff}
We will show that, with high probability, the optima we need use no price above a logarithmic multiple of $s_n$. We first cap the prices so that expectations exist. Put
\[
 q=1+2/\alpha,\qquad B=\log^{q+1}(\ep n),\qquad X_e=\min(W_e/s_n,B).
\]
Sections~\ref{sec:2}--\ref{sec:10} work with the matrix $X$. Write $C_0$ for its minimum cost and $\sigma_0$ for a minimum assignment chosen before any failure occurs. The choice may use $W$ and extra randomness. A superscript $X$ marks the versions of $D_j$, $A_j$ and $\Delta_e$ computed from $X$ and $\sigma_0$. The cutoff makes every expectation finite, whatever the upper tail of $F$. Section~\ref{sec:11} shows that with high probability it changes nothing. Throughout, $K$ and $c$ are positive constants that may change from line to line. They depend on $F$ and on parameters declared fixed, and $n$ is large. Table~\ref{tab:notation} lists the symbols that cross section boundaries.

\begin{table}[ht]
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l@{\quad}p{10.7cm}@{}}
\hline
$C_n,\sigma$;\; $D_j$;\; $A_j$ & minimum of $W$ and its chosen optimum; joint increase after $j$ failures; sum of the first $j$ separate quotes $\Delta_e$\\
$X$, $B$;\; $C_0,\sigma_0$ & prices in units of $s_n$, cut off at $B$; minimum of $X$ and its chosen optimum\\
$\tau_e$, $\beta$;\; $X^\beta(t)$, $C^\beta_t$ & arrival time of cell $e$ and the level to which arrivals raise prices; the matrix and its minimum at time $t$\\
$u_e(t)$, $Q_e(t)$, $J_e(t)$ & threshold of $e$ at time $t$, cut at $\beta$; indicator that $X_e<u_e(t)$; the quote $(u_e(t)-X_e)_+$ at time $t$\\
$H_e$;\; $R$ & starting threshold $u_e(0)$ at level $\beta=B$; limiting share of a threshold that is paid\\
$Y_{v\to w}$, $\Lambda$;\; $a_v<b_v$, $g_v$ & messages on the limiting tree and the intensity \eqref{eq:9}; the two smallest scores at $v$ and their gap\\
\hline
\end{tabular}
\medskip
\caption{Symbols used in several sections.}\label{tab:notation}
\end{table}

\lead{Low prices.} We use the following consequences of \eqref{eq:1}.
\begin{itemize}
\item[(i)] There are no heavy atoms near zero: $F(0)=0$ and $F(s-)/F(s)\to1$ as $s\downarrow0$. For the second claim compare $F(s-)$ with $F((1-\epsilon)s)$ and let $\epsilon\downarrow0$. For the first, $F(0)/F(s)\le F(\epsilon s)/F(s)\to\epsilon^\alpha<1$, while $F(s)\to F(0)$.
\item[(ii)] Hence $nF(s_n)\to1$ and $nF(s_nx)\to x^\alpha$ for fixed $x>0$.
\item[(iii)] For small $s$ we have $2^{\alpha/2}\le F(2s)/F(s)\le2^{2\alpha}$. Iteration gives $cs^{2\alpha}\le F(s)\le Ks^{\alpha/2}$ for small $s$. So $s_n$ and $1/s_n$ are polynomially bounded in $n$, and $s_nB\to0$. Iterating upwards from $s_n$ gives $nF(s_nx)\ge cx^{\alpha/2}$ for $1\le x\le B$.
\end{itemize}
For $0<u\le B$ write $P_n(u)=\pr(X_e<u)=F((s_nu)-)>0$, and $P_n(0)=0$. The strict inequality excludes the artificial atom of $X_e$ at $B$. Since $s_nB\to0$, (i) and \eqref{eq:1} give, for each fixed $0<r<1$,
\begin{equation*}\tag{1$'$}\label{eq:1p}
 \sup_{0<u\le B}\left|\frac{\pr(X_e\le ru)}{P_n(u)}-r^\alpha\right|\to0,
 \qquad
 \sup_{0<u<B}\frac{\pr(X_e=u)}{P_n(u)}\to0 .
\end{equation*}

\subsection{A cheap way to complete a partial assignment}
\begin{lemma}[Cheap completion]\label{lem:completion}
Retain each cell independently with a common probability at least $1/2$, independently of the prices. Retaining every cell is allowed. Fix $a_*>0$. Except on an event of probability $O(n^{-a_*})$, the following holds for all $r\ge1$, all partial assignments missing $r$ pairs, and all matchings $S$. The partial assignment can be completed, by removing some of its pairs and adding new ones, so that every new pair is retained and lies outside $S$, and the new pairs cost at most
\begin{equation}\label{eq:2}
 K r\log^q(\ep n/r)
\end{equation}
in total. Here $K$ depends on $a_*$ and $F$.
\end{lemma}

Restricting new pairs to retained cells will let us repair an assignment with cells that have not failed. The set $S$ will consist of pairs that have.

\begin{proof}
We first show that small sets have many cheap neighbors. Let $a_0=\lfloor n/4\rfloor+1$ and $t_a=(K_1\log(\ep n/a))^{2/\alpha}$, which is below $B$ for large $n$. We claim that, off an event of probability $O(n^{-a_*})$, for every $1\le a\le a_0$ any $a$ rows have at least $2a$ neighboring columns through retained cells of price at most $t_a$, even after any two matchings are deleted, and likewise with rows and columns exchanged. If this fails, there are an $a$-set and a $2a$-set such that at most $2a$ of these cells join the $a$-set to the complement of the $2a$-set before deletion. By (iii), the number of such cells is binomial with mean at least $K_2a\log(\ep n/a)$, where $K_2$ is as large as we like if $K_1$ is large. It is at most $2a$ with probability at most $\exp(-K_2a\log(\ep n/a)/8)$. There are at most $2(\ep n/a)^{3a}$ choices of the two sets. Summing over $a$ proves the claim.

Now let $j$ rows and $j$ columns be unmatched. Orient cells that may be added (retained, outside $S$ and the current matching, of price at most $t_{\min(j,a_0)}$) from rows to columns, and current matches from columns to rows. Search breadth first from all unmatched rows. Unless an unmatched column is reached, each round of two steps at least doubles the number of reached rows, until $a_0$ rows are reached, and one further round from $a_0$ of them reaches more than $n/2$ rows. The same search backwards from the unmatched columns gives more than $n/2$ rows from which an unmatched column can be reached. The two sets of rows intersect. So there is an augmenting path with $O(\log(\ep n/j))$ new cells, each of price $O(\log^{2/\alpha}(\ep n/j))$. Augment along it and repeat for $j=r,r-1,\ldots,1$. The total is at most $K\sum_{j\le r}\log^q(\ep n/j)$, which gives \eqref{eq:2}.
\end{proof}

\begin{corollary}[Optimal assignments use cheap pairs]\label{cor:cheap}
On the event of Lemma~\ref{lem:completion}, let $Y$ be a matrix with $X\le Y\le B$ that agrees with $X$ on the retained cells. Let $\pi$ minimize the $Y$-cost among assignments avoiding a given subset of a matching. For large $n$, the $r$th largest $Y$-price in $\pi$ is at most $K\log^q(\ep n/r)$ for every $r$. In particular all prices used by $\pi$ are below $B$, and their squares sum to at most $Kn$. If every cell is retained, forbidding one pair of an optimal assignment for $X$ raises the minimum by at most $K\log^q(\ep n)<B$.
\end{corollary}
\begin{proof}
Remove the $r$ most expensive pairs of $\pi$ and complete with \eqref{eq:2}, avoiding the forbidden pairs. New pairs have the same price in $X$ and $Y$. Since $\pi$ is optimal, the removed pairs cost at most \eqref{eq:2} in total, and the $r$th largest is at most their average. Sum the squares over $r$. For the last claim remove the pair and take $S$ to be that pair.
\end{proof}

The square bound also holds in expectation, because the exceptional event adds at most $nB^2\,O(n^{-a_*})$. We fix $a_*\ge5$, and take it larger in Section~\ref{sec:11}.

\subsection{One price at a time}
\begin{lemma}[The threshold of a price]\label{lem:one}
Fix all prices except that of $e$. Let $\Cout_e$ be the least cost of an assignment avoiding $e$, let $\Cin_e$ be the least cost of the other $n-1$ pairs in an assignment through $e$, and put $h_e=(\Cout_e-\Cin_e)_+$. Let $e$ have price $x\ge0$.
\begin{itemize}
\item[(a)] If $x<h_e$, then $e$ belongs to every optimum. If $e$ belongs to some optimum, then $x\le h_e$ and forbidding $e$ raises the minimum by $h_e-x$.
\item[(b)] Raising the price of $e$ from $x$ to $\max(x,\beta)$ raises the minimum by $(\min(h_e,\beta)-x)_+$.
\end{itemize}
\end{lemma}
\begin{proof}
The minimum is $\min(\Cout_e,\Cin_e+x)$. If $x<h_e$, only the second term attains it. If $e$ is in some optimum, then $\Cin_e+x\le\Cout_e$, and forbidding $e$ leaves $\Cout_e$. For (b), the minimum stops increasing in $x$ at $h_e$.
\end{proof}

The threshold $h_e$ is a function of the other prices only. This is the fact we use most.

\section{Failures that arrive one at a time}\label{sec:3}

The quote for a pair uses its threshold at the start. Its share of the joint increase uses the threshold after earlier failures. This section shows that few thresholds move by a noticeable amount. We work with a more symmetric experiment first: every cell can fail, whether or not it is in the optimum, and a failure raises a price instead of forbidding the cell. Section~\ref{sec:4} returns to bans on the original winning pairs.

\subsection{Clocks}
Give the cells independent uniform arrival times $\tau_e\in[0,1]$, independent of the prices and any tie-breaking randomness. Fix a level $1\le\beta\le B$. When $e$ arrives, raise its price from $X_e$ to $\max(X_e,\beta)$. Write $X^\beta(t)$ for the matrix at time $t$, $C^\beta_t$ for its minimum, and $\pi^\beta_t$ for a measurable choice of optimum, with $\pi^\beta_0=\sigma_0$. Let $I_e(t)=\ind_{\{\tau_e>t\}}$ indicate that $e$ has not arrived. The clocks run up to a deterministic time $t_n\to0$ with $nt_n$ bounded below by a positive constant. About $nt_n$ pairs of $\sigma_0$ then arrive. Every estimate below is uniform over $0\le t\le t_n$ and $1\le\beta\le B$. For this it is enough to prove it along arbitrary deterministic sequences of $t$ and $\beta$.

Why let every cell arrive? The argument varies a single price $X_e$ and holds everything else fixed. Whether $e$ is a winning pair depends on $X_e$. If only winning pairs had clocks, the set of clocks would change with the price being varied.

Apply Lemma~\ref{lem:one} to $X^\beta(t)$. Let $h_e(t)$ be the threshold computed from the current prices of the cells other than $e$, and put
\[
 u_e(t)=\min(h_e(t),\beta),\qquad Q_e(t)=\ind_{\{X_e<u_e(t)\}},\qquad J_e(t)=(u_e(t)-X_e)_+ .
\]
If $e$ has not arrived by time $t$, then $Q_e(t)=1$ puts $e$ in every optimum at time $t$, and the arrival of $e$ at that moment would raise the minimum by exactly $J_e(t)$. So $J_e(0)$ is the starting quote and $J_e(t)$ the quote at time $t$, both computed with price rises to the level $\beta$ in place of bans. Neither $u_e(0)$ nor $u_e(t)$ depends on $X_e$ or on $\tau_e$. We write $\E_e$ for expectation over $X_e$ alone.

\subsection{Stability}
\begin{proposition}[Nearly optimal assignments agree]\label{prop:stability}
Let $\pi$ and $\pi'$ be random assignments, possibly using extra randomness, whose expected costs in $X$ are both at most $\E C_0+o(n)$. Then they differ on $o(n)$ rows in expectation: $\E|\pi\setminus\pi'|=o(n)$.
\end{proposition}
The proof is in Sections~\ref{sec:7}--\ref{sec:10}, which do not use Sections~\ref{sec:3}--\ref{sec:6}.

\begin{corollary}\label{cor:early}
Uniformly in $t$ and $\beta$, $\E|\pi^\beta_t\setminus\sigma_0|=o(n)$. If $D(t_n)$ is the increase in the minimum of $X$ when the pairs of $\sigma_0$ that arrived by $t_n$ are forbidden, then $\E D(t_n)=o(n)$.
\end{corollary}
\begin{proof}
Let $r$ pairs of $\sigma_0$ arrive by $t_n$. Drop them and complete, using only cells that have not arrived by $t_n$ and avoiding the dropped pairs. Lemma~\ref{lem:completion} applies with retention probability $1-t_n$. The added cost is at most $Kr\log^q(\ep n/r)$. The function $v\log^q(\ep/v)$ is bounded on $(0,1]$ and tends to zero with $v$, and $\E(r/n)=t_n\to0$. Including at most $nB$ on the exceptional event, both $\E(C^\beta_t-C_0)$ and $\E D(t_n)$ are $o(n)$. Prices only rise, so the cost of $\pi^\beta_t$ in $X$ is at most $C^\beta_t$. Apply Proposition~\ref{prop:stability} to $\pi^\beta_t$ and $\sigma_0$.
\end{proof}

\subsection{Two bounds on thresholds}
\emph{Large thresholds are rare among used cells.} By \eqref{eq:1p}, a fixed fraction of the mass $P_n(u)$ lies in $(u/2,u)$, uniformly in $0<u\le B$. Given everything but $X_e$, the threshold $u=u_e(t)$ is fixed, and therefore
\begin{equation}\label{eq:3}
 u^2P_n(u)\le K\,\E_e\big[X_e^2Q_e(t)\big],\qquad
 \sum_e\E\big[I_e(t)u_e(t)^2Q_e(t)\big]\le Kn .
\end{equation}
The second bound follows from the first, since an unarrived cell with $Q_e(t)=1$ belongs to $\pi^\beta_t$ at price $X_e$, and the squares of the prices used by $\pi^\beta_t$ have expected sum at most $Kn$ by Corollary~\ref{cor:cheap}.

\emph{Ties are rare.} Suppose $e$ is unarrived, belongs to $\pi^\beta_t$, has $X_e<\beta$, and has $Q_e(t)=0$. Lemma~\ref{lem:one}(a) forces $X_e=h_e(t)$, with $0<h_e(t)<\beta$ since prices are almost surely positive. By \eqref{eq:1p} this atom has mass $o(P_n(h_e(t)))$ uniformly. Since $\sum_eI_e(t)Q_e(t)\le n$, the expected number of such cells is $o(n)$.

\subsection{A moved threshold changes a partner}
\begin{proposition}[Quotes seldom change]\label{prop:quotes}
Uniformly in $0\le t\le t_n$ and $1\le\beta\le B$,
\begin{equation}\label{eq:4}
 \sum_e\E\big[I_e(t)\,|J_e(t)-J_e(0)|\big]=o(n).
\end{equation}
\end{proposition}
Stability says that few pairs enter or leave the optimum. That alone is not enough. A pair can stay in the optimum while the cost of losing it changes. The proof uses the fact that the two thresholds of $e$ do not depend on its price. We may redraw that price, and a large difference between the thresholds would then show up as a change of partner.

\begin{proof}
\emph{Step 1: the indicators.} Consider unarrived cells with $X_e<\beta$. Up to the ties just counted, at time $t$ and at time zero, $Q_e(t)$ and $Q_e(0)$ are the indicators that $e$ belongs to $\pi^\beta_t$ and to $\sigma_0$. If $X_e\ge\beta$, both vanish. Corollary~\ref{cor:early} gives
\begin{equation}\label{eq:5}
 \sum_e\E\big[I_e(t)\,|Q_e(t)-Q_e(0)|\big]=o(n).
\end{equation}

\emph{Step 2: one cell.} Fix everything but $X_e$. Let $v\ge w$ be the larger and the smaller of $u_e(t)$ and $u_e(0)$. Fix $0<\epsilon<1$. If $w>(1-\epsilon)v$, then $|J_e(t)-J_e(0)|\le\epsilon v\,\ind_{\{X_e<v\}}$. Otherwise suppose $v>0$. By \eqref{eq:1p} there is $\rho_\epsilon<1$ with $P_n(w)\le\rho_\epsilon P_n(v)$ for all large $n$. The chance that $X_e$ falls in $[w,v)$, where exactly one of the two indicators equals one, is then at least $(1-\rho_\epsilon)P_n(v)$. Hence
\[
 \E_e|J_e(t)-J_e(0)|\le vP_n(v)\le\frac{v}{1-\rho_\epsilon}\,\E_e|Q_e(t)-Q_e(0)| .
\]
If $v=0$, both sides vanish.

\emph{Step 3: all cells.} Now $v=v_e$ varies with the cell. Since $\ind_{\{X_e<v_e\}}\le Q_e(t)+Q_e(0)$, the expected number of unarrived cells with $X_e<v_e$ is at most $2n$. By \eqref{eq:3}, $\sum_e\E[I_e(t)v_e^2\ind_{\{X_e<v_e\}}]=O(n)$. Cauchy--Schwarz bounds the contribution of the first case by $O(\epsilon n)$. In the second case it combines the square bound with \eqref{eq:5} and gives $(1-\rho_\epsilon)^{-1}\sqrt{O(n)\,o(n)}$. Let $n\to\infty$ and then $\epsilon\to0$.
\end{proof}

\subsection{Adding up the arrivals}
Let $A^\beta(t)=\sum_{\tau_e\le t}J_e(0)$ be the sum of the starting quotes of the cells that have arrived. Almost surely no two cells arrive together. If $e$ arrives at time $s$, the minimum jumps by $J_e(s)$. So $C^\beta_t-C_0-A^\beta(t)$ is the sum of $J_e(\tau_e)-J_e(0)$ over arrivals up to $t$, and its largest absolute value is at most the sum of the absolute terms. For a deterministic $s$, the difference $J_e(s)-J_e(0)$ is independent of $\tau_e$, and $\E I_e(s)=1-s$. Integrating over each clock and using \eqref{eq:4},
\begin{equation}\label{eq:6}
 \E\sup_{0\le t\le t_n}\big|C^\beta_t-C_0-A^\beta(t)\big|
 \le\int_0^{t_n}\frac{\sum_e\E\big[I_e(s)\,|J_e(s)-J_e(0)|\big]}{1-s}\,ds=o(nt_n).
\end{equation}
The bound is uniform in $1\le\beta\le B$. It uses no independence between repairs.

\section{Forbidding only the original winning pairs}\label{sec:4}

Now ignore every arrival outside $\sigma_0$ and replace price rises by bans. For $t\le t_n$ let $D(t)$ be the increase in the minimum of $X$ when the pairs of $\sigma_0$ that arrived by $t$ are forbidden together. Let $A(t)$ be the sum of their quotes $\Delta^X_e$.

\begin{proposition}[Additivity in units of $s_n$]\label{prop:additive}
We have $\E\sup_{t\le t_n}|D(t)-A(t)|=o(nt_n)$. Consequently, for every deterministic $1\le k=o(n)$, $\E\max_{0\le j\le k}|D^X_j-A^X_j|=o(k)$.
\end{proposition}

\subsection{The joint increase is not much larger}
Take $\beta=B$. By Corollary~\ref{cor:cheap}, on the event of Lemma~\ref{lem:completion} with the cells unarrived by $t_n$ retained, no optimum of $X^B(t)$ uses a price $B$, for any $t\le t_n$. It therefore uses no arrived cell and obeys the bans. Thus $D(t)\le C^B_t-C_0$. For $e\in\sigma_0$, Lemma~\ref{lem:one} gives $J^B_e(0)\le\Delta^X_e$, and $J^B_e(0)=0$ for other cells, so always $A^B(t)\le A(t)$. Also $D(t)\le nB$ by a cyclic shift of $\sigma_0$. With \eqref{eq:6} and $nB\,O(n^{-5})$ for the exceptional event,
\[
 \E\sup_{t\le t_n}(D(t)-A(t))_+=o(nt_n).
\]

\subsection{The joint increase is not much smaller}
For the reverse inequality we take an optimal repair and price it in the raised matrix. That matrix also raises arrived cells outside $\sigma_0$, and the repair may use some of them. We therefore use a \emph{fixed} level $\beta$, so that each such cell costs at most $\beta$ extra.

\emph{Loss from the fixed level.} On the event of Lemma~\ref{lem:completion} with every cell retained, $J^B_e(0)=\Delta^X_e$ for $e\in\sigma_0$. Indeed, if $e$ is raised to $B$, a plan that uses it would gain by dropping $e$ and completing without it. Write $H_e=u_e(0)$ at level $B$. At level $\beta$ the threshold is $\min(H_e,\beta)$. The starting quotes are independent of the clocks, so by \eqref{eq:3}
\begin{equation}\label{eq:7}
 \E\big[A(t_n)-A^\beta(t_n)\big]
 \le t_n\Big[o(1)+\E\sum_eH_e\,Q^B_e(0)\,\ind_{\{H_e>\beta\}}\Big]
 \le t_n\big[o(1)+Kn/\beta\big].
\end{equation}
The exceptional event contributes at most $n^2B\,O(n^{-5})$ inside the bracket. The loss $A(t)-A^\beta(t)$ is nondecreasing in $t$. For later use, the same reasoning gives $\E\sum_{e\in\sigma_0}(\Delta^X_e)^2=O(n)$.

\emph{Choose the worst prefix without looking at the other clocks.} Consider time zero and the arrival times of pairs of $\sigma_0$ up to $t_n$. Let $T$ be the first of these at which $A(t)-D(t)$ is largest. Let $\pi_*$ be an optimal repair at that time, so $\pi_*$ avoids the pairs of $\sigma_0$ that arrived by $T$ and costs $C_0+D(T)$ in $X$. The time $T$ may look into the future of the clocks on $\sigma_0$. It uses no clock outside $\sigma_0$, and neither does $\pi_*$. Since $D(T)\le D(t_n)$, Corollary~\ref{cor:early} and Proposition~\ref{prop:stability} give $\E|\pi_*\setminus\sigma_0|=o(n)$.

Price $\pi_*$ in $X^\beta(T)$. Its pairs in $\sigma_0$ have not arrived. Conditional on the prices, the tie-breaking seed and the clocks on $\sigma_0$, each of its other pairs has arrived with probability $T\le t_n$, and then costs at most $\beta$ extra. Hence, for fixed $\beta$,
\[
 \E\big(C^\beta_T-C_0-D(T)\big)_+\le\beta t_n\,\E|\pi_*\setminus\sigma_0|=o(nt_n).
\]
Here we must not condition on the event of Lemma~\ref{lem:completion} for the cells unarrived by $t_n$, since that would reveal clocks outside $\sigma_0$. Finally,
\[
 A(T)-D(T)\le\big[A(t_n)-A^\beta(t_n)\big]+\sup_{t\le t_n}\big|A^\beta(t)-(C^\beta_t-C_0)\big|+\big(C^\beta_T-C_0-D(T)\big)_+ .
\]
Divide the expectations by $nt_n$, use \eqref{eq:7} and \eqref{eq:6}, let $n\to\infty$ and then $\beta\to\infty$. This proves the first claim of Proposition~\ref{prop:additive}.

\subsection{From a random number of arrivals to a list of \texorpdfstring{$k$}{k}}
Take $t_n=2k/n$. Let $\nu$ be the number of pairs of $\sigma_0$ that arrive by $t_n$. It is binomial with mean $2k$. It is independent of the matrix, of $\sigma_0$ and of the order in which the pairs of $\sigma_0$ arrive, which is uniform. Since $\E[\nu\ind_{\{\nu\ge k\}}]\ge k$ and $\E\nu^2\le6k^2$, Cauchy--Schwarz gives $\pr(\nu\ge k)\ge1/6$. If $\nu\ge k$, the times up to $t_n$ include the first $k$ failures. Therefore
\[
 \tfrac16\,\E\max_{j\le k}|D^X_j-A^X_j|\le\E\sup_{t\le t_n}|D(t)-A(t)|=o(k).
\]
This also covers bounded $k$, since no concentration of $\nu$ is needed. Proposition~\ref{prop:additive} is proved.\qed

\section{The split of a threshold, on one matrix}\label{sec:5}

Return to time zero with $\beta=B$. Write $H_e=u_e(0)$ and $Q_e=\ind_{\{X_e<H_e\}}$. On the event of Lemma~\ref{lem:completion} with every cell retained, $H_e=X_e+\Delta^X_e$ for $e\in\sigma_0$ by Section~\ref{sec:4}. All cells with $Q_e=1$ belong to $\sigma_0$, and all but $o(n)$ pairs of $\sigma_0$ in expectation have $Q_e=1$. Also $\E\sum_{e\in\sigma_0}H_e^2=O(n)$, by \eqref{eq:3} where $Q_e=1$ and by the square bound on prices where $H_e\le X_e$.

Let $R$ have distribution function $r^\alpha$ on $[0,1]$. For a bounded continuous function $\psi$ on $[0,\infty)^2$ put
\[
 \overline\psi(h)=\E\,\psi(hR,h)=\int_0^1\psi(hr,h)\,\alpha r^{\alpha-1}\,dr .
\]

\begin{proposition}[The split on one matrix]\label{prop:split}
For every bounded continuous $\psi$,
\begin{equation}\label{eq:8}
 \frac1n\sum_{e\in\sigma_0}\big[\psi(X_e,H_e)-\overline\psi(H_e)\big]\goL0 .
\end{equation}
\end{proposition}

For one cell with the others fixed, this is \eqref{eq:1p}: given $X_e<H_e=h$, the share $X_e/h$ has nearly the law of $R$. The winning pairs of one matrix, however, are chosen together, and the price of one affects the threshold of another. We need a law of large numbers across dependent cells. The device is to measure the threshold of $f$ in a way that ignores the price of $e$.

\begin{proof}
Let $m_n(h)=\E[\psi(X_e,h)\mid X_e<h]$ for $0<h\le B$, and $m_n(0)=0$. Define the centered score $\zeta_e=Q_e[\psi(X_e,H_e)-m_n(H_e)]$. Then $\E_e\zeta_e=0$. We show that $\E(\frac1n\sum_e\zeta_e)^2\to0$.

Let $n\ge3$ and take distinct cells $e,f$. Recompute the threshold of $f$ with $e$ \emph{required} in both optimizations of Lemma~\ref{lem:one}, and let $\zeta_f^{[e]}$ be the resulting score. If $e$ and $f$ share a row or a column, set $\zeta_f^{[e]}=0$. Requiring $e$ on both sides makes its price cancel from the difference. So $\zeta_f^{[e]}$ does not depend on $X_e$, and $\E[\zeta_e\zeta_f^{[e]}]=0$. Thus $\E\zeta_e\zeta_f=\E\,\zeta_e(\zeta_f-\zeta_f^{[e]})$.

When can this be nonzero? If $\zeta_e\ne0$, then $e$ is in every optimum, so $e\in\sigma_0$, and $\sigma_0$ remains optimal when $e$ is required. If $f\notin\sigma_0$, both scores of $f$ vanish. If $f\in\sigma_0$, the best plan through $f$ is $\sigma_0$ in both computations. Let $\sigma^{-f}$ be a least-cost assignment avoiding $f$. If it contains $e$, the best plan avoiding $f$ is also the same in both computations. The two scores can differ only if $e\in\sigma_0\setminus\sigma^{-f}$. This covers ties as well. The diagonal and off-diagonal terms together give
\[
 \E\Big(\sum_e\zeta_e\Big)^2\le K_\psi\Big(n+\E\sum_{f\in\sigma_0}|\sigma_0\setminus\sigma^{-f}|\Big).
\]
Let $\sigma^{-*}$ be the one of these $n$ alternatives that is farthest from $\sigma_0$, with ties broken deterministically. By Corollary~\ref{cor:cheap}, its cost exceeds $C_0$ by at most $K\log^q(\ep n)$, or $nB$ on the exceptional event. Proposition~\ref{prop:stability} gives $\E|\sigma_0\setminus\sigma^{-*}|=o(n)$. The sum over $f$ is at most $n$ times this, so the right side is $o(n^2)$.

It remains to replace $m_n$ by $\overline\psi$. By \eqref{eq:1p} and uniform continuity, $m_n(h)-\overline\psi(h)\to0$ uniformly on $0<h\le M$ for each $M$. Thresholds above $M$ make up at most a fraction $O(M^{-2})$ of $\sigma_0$ in expectation. The $o(n)$ pairs with $Q_e=0$ contribute $o(1)$.
\end{proof}

\section{The reciprocal law and a fixed number of failures}\label{sec:6}

We prove Theorems~\ref{thm:B} and~\ref{thm:C} for $X$. From Section~\ref{sec:10} we use Proposition~\ref{prop:limits}: $C_0/n\to c_\alpha$ in $L^1$, and the empirical law of the prices on $\sigma_0$ has a limit, the law of a variable $Z$ with $\E Z=c_\alpha$.

\subsection{The average quote}
Apply \eqref{eq:8} to $\psi(x,h)=\min(x,M)$ and let $M\to\infty$, controlling the truncation by the square bounds. Since $\E R=\alpha/(1+\alpha)$, the average of $X_e$ over $\sigma_0$ differs by $o_{L^1}(1)$ from $\alpha/(1+\alpha)$ times the average of $H_e$. Subtract the price paid from the threshold, using $H_e-X_e=\Delta^X_e$ off the exceptional event:
\[
 \frac1n\sum_{e\in\sigma_0}\Delta^X_e-\frac{C_0}{\alpha n}\goL0 .
\]
This is the split of Figure~\ref{fig:split}, averaged over one matrix. The average quote therefore tends to $c_\alpha/\alpha$ in $L^1$.

Sample $k$ pairs without replacement. Given the matrix and $\sigma_0$, $A^X_k/k$ has the average quote as its mean, and its variance is at most $\sum_{e\in\sigma_0}(\Delta^X_e)^2/(nk)$. The expectation of this bound is $O(1/k)$ by Section~\ref{sec:4}. For $k\to\infty$ we get $A^X_k/k\to c_\alpha/\alpha$ in $L^1$, and Proposition~\ref{prop:additive} replaces $A^X_k$ by $D^X_k$. For bounded $k$ the same proposition gives $\E D^X_k/k\to c_\alpha/\alpha$. The ratio in probability follows by division since $c_\alpha>0$. Section~\ref{sec:11} treats its mean.

\subsection{The law of one quote}\label{sec:G}
Let $Y,Y'$ be independent with the law $\mu$ constructed in Section~\ref{sec:7}, and let $S=Y+Y'$. Section~\ref{sec:8} shows that
\[
 \pr(Z\in dx)=\pr(S>x)\,d(x^\alpha)\quad(x>0),\qquad \E S_+^\alpha=1 .
\]
Read this as follows: a cell of price $x$ is used when $x$ is below a threshold distributed as $S$. Let $H$ have the law $h^\alpha\,\pr(S\in dh)$ on $h>0$, let $R$ be independent of $H$ with distribution function $r^\alpha$, and put
\[
 G=H(1-R).
\]
Integrating over $h$ shows that $HR$ has the law of $Z$. The variable $G$ is the part of the threshold that is lost on failure, with
\[
 \pr(G>x)=\E(1-x/H)_+^\alpha=\E(S-x)_+^\alpha\qquad(x\ge0).
\]
It is nonconstant because $S$ is unbounded above. Since $\E R>0$ and $\E Z<\infty$, independence gives $\E H<\infty$ and $c_\alpha=\E Z=\alpha\,\E H/(1+\alpha)$. Hence $\E G=\E H/(1+\alpha)=c_\alpha/\alpha$.

\lead{Recovering thresholds from prices.} We know the limit law of the prices $X_e$ and want the joint law with the quotes. Let $f$ be smooth with compact support in $[0,\infty)$ and take $\psi(x,h)=f(x)+(x/\alpha)f'(x)$. Integrating the derivative of $r^\alpha f(hr)$ over $0<r<1$ gives $\overline\psi(h)=f(h)$ for all $h\ge0$. So \eqref{eq:8} says that the average of $f(H_e)$ over $\sigma_0$ converges in probability to $\E\psi(HR,H)=\E f(H)$. With the square bound for tightness, the empirical law of the $H_e$ converges weakly in probability to the law of $H$. For bounded continuous $\phi$, use \eqref{eq:8} again with $\psi(x,h)=\phi(x,(h-x)_+)$. This gives
\[
 (X_e,\Delta^X_e)\ \Longrightarrow\ (HR,\,H(1-R))\qquad(e\text{ uniform on }\sigma_0),
\]
conditionally on the matrix, weakly in probability.

\lead{Exponential costs.} The limits in Theorems~\ref{thm:B} and~\ref{thm:C} do not involve $\mu$, so any solution of \eqref{eq:9} may be used to compute them. For $\alpha=1$ take $\pr(Y>x)=1/(1+\ep^x)$. Then $\Lambda(x)=\E(x+Y)_+=\log(1+\ep^x)$, and \eqref{eq:9} holds. Integrating by parts,
\[
 \pr(G>x)=\E\Lambda(Y-x)=\int_0^\infty\frac{\ep^{-x}\,dz}{(1+z)(1+z\ep^{-x})}=\frac{x}{\ep^x-1}\qquad(x>0).
\]
Here $R$ is uniform, so $HR$ and $H(1-R)$ have the same law, and $c_1=\int_0^\infty x/(\ep^x-1)\,dx=\pi^2/6$. This agrees with \cite[Theorems~1--2]{Aldous}. The two parts are exchangeable. We do not claim that they are independent.

\subsection{Successive increments}
Fix $m$. Condition on the matrix and on any randomness used to break ties, so that $\sigma_0$ is known. Draw $m$ pairs of $\sigma_0$ with replacement. Their quotes are independent draws from the empirical law of $(\Delta^X_e)_{e\in\sigma_0}$, which converges weakly in probability to the law of $G$. Drawing without replacement changes this only if a pair repeats, which has probability at most $\binom m2/n$. So conditional expectations of bounded Lipschitz functions of the quotes converge in probability to those for $m$ independent copies of $G$.

Each increment $D^X_j-D^X_{j-1}$ differs from its quote by at most $2\max_{i\le m}|D^X_i-A^X_i|$, which tends to zero in $L^1$ by Proposition~\ref{prop:additive}. The conditional expectations change by $o_{L^1}(1)$. They are bounded, so they also converge in $L^1$, and averaging out the tie-breaking randomness preserves this. Theorem~\ref{thm:C} holds for $X$.

\section{Messages on the limiting tree}\label{sec:7}

Sections~\ref{sec:7}--\ref{sec:10} prove Proposition~\ref{prop:stability} and Proposition~\ref{prop:limits}. This section constructs the random variables that describe an optimal matching on the limiting tree.

\subsection{The local picture}
Keep the entries of $X$ of size at most $\ell$ and look outwards from one row. By (ii) in Section~\ref{sec:2}, the number of such entries in the row is approximately Poisson with mean $\ell^\alpha$. They lead to different columns, each of which again sees about $\ell^\alpha$ further entries, and a bounded neighborhood contains no cycle with probability tending to one. The limit is the Poisson weighted infinite tree. Every vertex has infinitely many children. The lengths of the edges to them form a Poisson process on $(0,\infty)$ of intensity $d(x^\alpha)$, independently for different vertices.

\subsection{What a message means}\label{sec:message}
Cut a finite tree at an edge $\{v,w\}$. To compare two choices at $v$, allow each leaf of the original tree to pay a fixed fee instead of matching. All other vertices must be matched. Without this boundary rule, parity would make one of the two choices impossible.

Write $Y_{v\to w}$ for the minimum cost on the $v$ side with $v$ covered there, minus the minimum with $v$ reserved for $w$ (the cut edge is not charged). At a leaf this difference is its fee. At an internal vertex, matching $v$ to $z$ costs $\xi_{vz}$ but saves $Y_{z\to v}$ on the other side of that edge. Thus
\[
 Y_{v\to w}=\min_{z\sim v,\;z\ne w}\big(\xi_{vz}-Y_{z\to v}\big).
\]
Joining the two sides saves $Y_{v\to w}+Y_{w\to v}$ and costs $\xi_{vw}$. This is the threshold rule of Lemma~\ref{lem:one}. On the infinite tree we construct these messages by recursion, without subtracting infinite costs.

\subsection{A law that reproduces itself}
\begin{lemma}\label{lem:law}
There is a probability law $\mu$ on $\mathbb R$ with the following property. Let $Y,Y_1,Y_2,\ldots$ be independent with law $\mu$, and independent of a Poisson process $(\xi_i)$ of intensity $d(x^\alpha)$ on $(0,\infty)$. Then
\begin{equation}\label{eq:9}
 Y\ \overset d=\ \min_i(\xi_i-Y_i),\qquad
 \pr(Y>x)=\ep^{-\Lambda(x)},\qquad
 \Lambda(x)=\E(x+Y)_+^\alpha\quad(x\in\mathbb R).
\end{equation}
All absolute moments of $\mu$ are finite. The function $\Lambda$ is continuous and strictly increasing, with limits $0$ and $\infty$ at $-\infty$ and $\infty$. The scores $\xi_i-Y_i$ form a Poisson process on $\mathbb R$ with $\Lambda(x)$ expected points in $(-\infty,x]$.
\end{lemma}
We use only existence. The proof does not claim that $\mu$ is unique.

\begin{proof}
The number of scores in $(-\infty,x]$ is Poisson with mean $\int_0^\infty\pr(s-Y\le x)\,d(s^\alpha)=\E(x+Y)_+^\alpha$. This gives the last statement and the equivalence of the first two identities in \eqref{eq:9}.

\emph{A bounded version.} For $L>0$ replace the output $\min_i(\xi_i-Y_i)$ by its minimum with $L$. If the inputs lie in $[-L,L]$, so does the output. For $-L\le x<L$ its survival function is $\exp[-\int(x+y)_+^\alpha\,d\mu(y)]$, which is continuous in $\mu$ for weak convergence. The laws on $[-L,L]$ form a compact convex set, so the Schauder--Tychonoff theorem gives a fixed point. Let $Y_L$ have this law, and let $a<b$ be the two smallest scores before the cap is applied.

\emph{Positive mass does not vanish.} Let $v=\pr(Y_L>0)$. The number of negative scores is Poisson with mean $-\log v$. We claim that
\begin{equation}\label{eq:10}
 1-v\ \le\ \pr(b>0)=v(1-\log v).
\end{equation}
The equality says that there is at most one negative score. For the inequality, use the insertion formula for Poisson processes. Insert a point of length $s$ with message $U$, and let $V$ be the capped minimum of the other scores. Then $U$ and $V$ are independent copies of $Y_L$. Up to null events, the inserted point is the smallest and lies below $L$ exactly when $s<U+V$. If the smallest score is negative, its message $U$ is positive. So
\begin{align*}
 1-v&\le\int_0^\infty\pr(s<U+V,\ U>0)\,d(s^\alpha)
 =\int_0^\infty\pr(s<U+V,\ V>0)\,d(s^\alpha)\\
 &=\pr(a<L,\ b>0)\le\pr(b>0).
\end{align*}
The first equality exchanges $U$ and $V$. The second counts the smallest point, whose remaining scores are all positive. As $v\to0$ the left side of \eqref{eq:10} tends to one and the right side to zero. So $v$ is bounded below by a positive constant $v_0$, uniformly in $L$.

\emph{Remove the cap.} For $t\ge0$, $\pr(Y_L>t)\le\exp(-v_0t^\alpha)$ and $\pr(Y_L<-t)\le\E(Y_L-t)_+^\alpha$. These bounds are uniform in $L$ and control all absolute moments. Take a weak limit as $L\to\infty$ along a subsequence. By uniform integrability the formula for the survival function passes to the limit at continuity points, and then at every $x$ because $\Lambda$ is continuous. Since $\Lambda$ is finite, $Y$ is unbounded above, so $\Lambda$ is strictly increasing. The limits of $\Lambda$ are clear.
\end{proof}

\section{Which tree edges can be optimal?}\label{sec:8}

\subsection{The message tree}
Fix a law $\mu$ from Lemma~\ref{lem:law}. Cut the tree at a large depth. Give the vertices there independent messages of law $\mu$ towards the root, and compute the upward messages of all vertices above them by the recursion
\[
 Y_{v\to w}=\min_{z\sim v,\;z\ne w}(\xi_{vz}-Y_{z\to v}).
\]
By \eqref{eq:9} the resulting laws for different depths are consistent. Kolmogorov's extension theorem gives a tree in which every vertex carries a message towards the root, and the marked branches below the children of a vertex are independent. Then compute the messages away from the root, working outwards with the same recursion. We call the result the \emph{message tree}. The messages may carry randomness beyond the lengths.

At a vertex $v$ the \emph{score} of a neighbor $w$ is $\xi_{vw}-Y_{w\to v}$. By Lemma~\ref{lem:law} the scores at the root form a Poisson process with cumulative intensity $\Lambda$. Its two smallest points $a_o<b_o$ are distinct and integrable. The first has law $\mu$, and $\pr(b_o>x)=(1+\Lambda(x))\ep^{-\Lambda(x)}$.

\subsection{Moving the root}
Give the root one of the two types, row or column, with equal probability, and alternate types down the tree. Call the law of a tree with extra marks \emph{invariant} if, for every nonnegative measurable function of the marked tree and a distinguished oriented edge, the expected sum over the edges leaving the root is unchanged when the distinguished edge is reversed and the root is moved to its other end.

\emph{The message tree is invariant.} Attach to each child of the root its whole marked branch. By the insertion formula, the expected sum over edges at the root is an integral over $d(s^\alpha)$ of two independent marked branches joined by an edge of length $s$. The messages across the edge come from the two sides, and the others are then computed outwards. This description is symmetric. Consequently an almost sure property of the root passes to its neighbors, and so to every vertex.

\emph{Marks can be joined.} Suppose the same tree of lengths and types carries two invariant kinds of marks. Sample them independently given the lengths and types. The joint law is again invariant. To see this, restrict the sum to edges of length at most $\ell$, which gives a finite measure. Given the lengths and the distinguished edge, each kind of mark has its original conditional law. Reversing the edge carries this conditional law to the one seen from the other end, by uniqueness of disintegrations. The product of two such laws has the same property. Let $\ell\to\infty$. The lengths at a vertex are distinct, so its neighbors can be named by rank.

\emph{Walking along a matching.} If the marks include an invariant perfect matching $N$, then moving the root to its partner in $N$ preserves the law. Apply the definition to the single edge of $N$ at the root.

\subsection{A lower bound at every vertex}
At each vertex $v$ let $a_v<b_v$ be the two smallest scores, and put $g_v=b_v-a_v$ and $d_v=(a_v+b_v)/2$. Let each vertex choose the neighbor with the smallest score.

\begin{proposition}\label{prop:tree}
The choices are mutual and form an invariant perfect matching $M$. The two ends of each edge of $M$ have equal gaps. The expected cost of $M$ at the root, $c_\alpha=\E\,\xi_{o,M(o)}$, equals $2\E d_o$ and lies in $(0,\infty)$. Every invariant perfect matching $N$ has $\E\,\xi_{o,N(o)}\ge c_\alpha$. If equality holds, and $N$ is joined to the message tree, then almost surely every edge $\{v,w\}$ of $N$ outside $M$ satisfies $g_v=g_w$, and $v$ and $w$ are each other's second choice.
\end{proposition}
\begin{proof}
Vertex $v$ chooses $w$ when $\xi_{vw}-Y_{w\to v}$ is below all its other scores, that is, below $Y_{v\to w}$. This is the condition $\xi_{vw}<Y_{v\to w}+Y_{w\to v}$, which is symmetric in $v$ and $w$. So $M$ is a perfect matching. It is a function of the message tree, hence invariant.

On an edge $\{v,w\}$ of $M$, the message $Y_{w\to v}$ is the smallest score at $w$ apart from that of $v$, which is $b_w$. So $\xi_{vw}=a_v+b_w=b_v+a_w$. It follows that $g_v=g_w$ and $\xi_{vw}=d_v+d_w$.

On any other edge, $Y_{w\to v}=a_w$ and $Y_{v\to w}=a_v$, and neither end is the best choice of the other. So
\[
 \xi_{vw}\ \ge\ \max(b_v+a_w,\;a_v+b_w)=d_v+d_w+\tfrac12|g_v-g_w| .
\]
If $\xi_{vw}=d_v+d_w$, then $g_v=g_w$ and both terms of the maximum equal $\xi_{vw}$, which makes each vertex the second choice of the other.

Join $N$ to the message tree. Since moving the root to $N(o)$ preserves the law, $\E d_{N(o)}=\E d_o$, and $\E\,\xi_{o,N(o)}\ge2\E d_o$, with equality for $M$. Lengths are positive and $d_o$ is integrable, so $c_\alpha\in(0,\infty)$. If $N$ attains $c_\alpha$, its edge at the root satisfies $\xi=d_v+d_w$ almost surely, and by invariance so does each of its edges.
\end{proof}

We can now justify the formula for $Z=\xi_{o,M(o)}$ used in Section~\ref{sec:6}. Insert an edge of length $x$ at the root, with message $Y$ from the child, and let $Y'$ be the smallest of the other scores. These are independent with law $\mu$. The edge is in $M$ exactly when $x<S=Y+Y'$. This gives $\pr(Z\in dx)=\pr(S>x)\,d(x^\alpha)$, and the total mass is $\E S_+^\alpha=1$. The two smallest scores are then $x-Y$ and $Y'$, so $g_o=S-x$ and $(Z,g_o)$ has the law of $(HR,H(1-R))$. Thus the root gap has the limiting law $G$ of a single finite-matrix quote. This identification does not require a difference of total costs on the infinite tree.

\section{An alternating path cannot go on forever}\label{sec:9}

\begin{proposition}\label{prop:unique}
Let $N$ be an invariant perfect matching with $\E\,\xi_{o,N(o)}=c_\alpha$, joined to the message tree. Then $N=M$ almost surely. Consequently the partner of the root in $M$ is almost surely a measurable function of the rooted tree of lengths and types.
\end{proposition}

We call $N$ the rival. In Figure~\ref{fig:swap}, the original matches and the crossed matches form a cycle of four steps. The tree has no cycles, so a disagreement between $M$ and $N$ starts an alternating path that never closes. We show that such a path needs infinitely many successes in tests that each have a fresh chance to fail.

\subsection{The path, and how to find it without the rival}
Suppose $N(o)\ne M(o)$. Walk from $x_0=o$ to $x_1=M(x_0)$, then to $x_2=N(x_1)$, then to $x_3=M(x_2)$, and so on. If $M$ and $N$ disagree at a vertex, they disagree at both of its partners. So the disagreement persists, and the path never turns back. Since a tree has no cycles, the path moves strictly downwards from the root. By Proposition~\ref{prop:tree}, all the gaps $g_{x_i}$ equal $g_o>0$.

The same path can be described using the message tree alone. \emph{From each vertex go to the child with the smallest score.} At $x_0$ all neighbors are children, and the best is $M(x_0)$. At an odd step the parent is the best neighbor, and $N(x_i)$ is the second choice, which is the best child. At a positive even step the parent is the second choice, and the best neighbor $M(x_i)$ is the best child. Call the path found by this rule the \emph{ray}. It is defined for every message tree, whether or not a rival disagrees with $M$ at the root. From now on $x_0,x_1,\ldots$ denotes the ray.

Let $U_i<V_i$ be the two smallest scores \emph{among the children} of $x_i$. For $i\ge1$, $U_i$ is the message from $x_i$ to its parent. Suppose there is disagreement at the root and let $i\ge2$ be even. Then the parent has the second smallest score at $x_i$, so the best child has the smallest score and every other child scores at least $b_{x_i}$. Thus
\begin{equation}\label{eq:11}
 U_i=a_{x_i},\qquad V_i-U_i\ \ge\ b_{x_i}-a_{x_i}=g_o .
\end{equation}
Fix $\delta>0$, and say that $x_i$ \emph{passes the test} if $V_i-U_i\ge\delta$. Along a disagreement with $g_o\ge\delta$, every positive even step passes.

\subsection{What the choices reveal, and what is still random}\label{sec:reveal}
How likely is it that $x_i$ passes the test? The vertex $x_i$ was selected by comparing scores, so it is not a typical vertex. We therefore list what has been seen when we arrive there.

For each $i$, let $\mathcal L_i$ be the list of the children of $x_i$, with the length of the edge to each child and the message coming up from it. Let $\mathcal F_i$ be the information in the root type and $\mathcal L_0,\ldots,\mathcal L_{i-1}$. It determines the vertex $x_i$, because each choice was made from a list already seen. For $i\ge1$ it determines $U_i$, because $\mathcal L_{i-1}$ contains the message from $x_i$, and that message is the smallest score among the children of $x_i$. It does not contain $\mathcal L_i$. In particular we know the smallest child score at $x_i$ before we have looked at its children.

\begin{lemma}[A selected branch, given its minimum]\label{lem:selected}
Let $\mathcal Q$ be the law of the marked branch at a non-root vertex, that is, the vertex and its descendants with their lengths and upward messages. Let $\mathcal Q_u$ be its conditional law given that the smallest child score at the top vertex is $u$. Then for every $i\ge1$, the conditional law of the marked branch at $x_i$ given $\mathcal F_i$ is $\mathcal Q_{U_i}$.
\end{lemma}
\begin{proof}
Start with a branch of law $\mathcal Q$ and reveal the list at its top vertex. The branches below the children are independent, and the message of a child $z$ is the smallest child score in the branch at $z$. So given the list, the branches at the children $z$ are independent with laws $\mathcal Q_{Y_z}$, where $Y_z$ is the listed message of $z$. The same is true if the original branch has law $\mathcal Q_u$. The extra condition fixes the smallest score on the list. That is a function of the list, so once the list is known it says nothing more about the branches below. The root has a list of the same kind, so this also holds there.

Now argue by induction. Given $\mathcal L_0$ and the root type, the child $x_1$ is selected by a rule that uses only $\mathcal L_0$, so its branch has law $\mathcal Q_{Y_{x_1}}=\mathcal Q_{U_1}$. If the branch at $x_i$ has law $\mathcal Q_{U_i}$ given $\mathcal F_i$, reveal $\mathcal L_i$. By the previous paragraph the branch at each child $z$ of $x_i$ has law $\mathcal Q_{Y_z}$ given $\mathcal F_{i+1}$. The next vertex $x_{i+1}$ is selected from $\mathcal L_i$, so its branch has law $\mathcal Q_{U_{i+1}}$. The laws $\mathcal Q_u$ are defined for $\mu$-almost every $u$. Each \emph{fixed} non-root vertex, indexed by child ranks in length order, sends an upward message of law $\mu$. There are countably many such vertices, so almost surely none sends an exceptional value, even along the selected ray.
\end{proof}

Selection does introduce a bias. A child with a large message is more likely to have the smallest score. By the insertion formula, the message $U_1$ of the first choice has law $\Lambda(u)\,\mu(du)$ instead of $\mu(du)$. The lemma says that this bias acts only through the value $U_i$, which we know. The other scores at $x_i$ are as random as they ever were, except that they lie above $U_i$ (Figure~\ref{fig:reveal}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=2mm]},
  v/.style={circle,draw,thick,fill=white,minimum size=6.2mm,inner sep=0pt,font=\small},
  q/.style={circle,draw,densely dotted,thick,fill=white,minimum size=4.2mm,inner sep=0pt,font=\scriptsize},
  m/.style={line width=1.9pt},
  n/.style={line width=1.1pt,dashed},
  sib/.style={black!55,line width=.6pt}]
 % left: ray
 \fill[black!9,rounded corners=4pt] (-.85,-3.05) rectangle (3.75,.5);
 \node[v] (x0) at (0,0) {$x_0$};
 \node[v] (x1) at (.6,-1.15) {$x_1$};
 \node[v] (x2) at (1.2,-2.3) {$x_2$};
 \draw[m] (x0)--(x1); \draw[n] (x1)--(x2);
 \foreach \a/\b/\p in {1.25/-.62/x0,1.6/-.42/x0,1.85/-1.72/x1,2.2/-1.5/x1}{
  \draw[sib] (\p)--(\a,\b); \fill[black!55] (\a,\b) circle (1.4pt);}
 \node[font=\footnotesize,anchor=west] at (1.75,-.2) {list $\mathcal L_0$};
 \node[font=\footnotesize,anchor=west] at (2.3,-1.32) {list $\mathcal L_1$};
 \node[font=\footnotesize,anchor=west] at (1.65,-2.45) {$U_2$ is known};
 \node[font=\footnotesize\bfseries,anchor=west,align=left] at (-.8,-2.45) {revealed\\[1pt] $\mathcal F_2$};
 \node[q] (c1) at (.6,-3.95) {?};\node[q] (c2) at (1.6,-3.95) {?};\node[q] (c3) at (2.6,-3.95) {?};
 \foreach \c in {c1,c2,c3} \draw[sib,densely dotted] (x2)--(\c);
 \node[font=\footnotesize] at (1.6,-4.48) {list $\mathcal L_2$: not yet seen};
 % right: scores of x_2 on the Lambda scale
 \begin{scope}[xshift=5.1cm,yshift=-1.35cm]
  \node[font=\footnotesize,anchor=west] at (0,1.55) {scores of the children of $x_2$, on the scale $\Lambda$};
  \fill[black!9] (0,-.16) rectangle (3.0,.16);
  \fill[red!55!black!22] (3.0,-.16) rectangle (5.6,.16);
  \draw[->,thick] (0,0)--(9.35,0);
  \draw[thick] (0,-.16)--(0,.16); \node[below,font=\footnotesize] at (0,-.18) {$0$};
  \fill (3.0,0) circle (3pt);
  \node[below,font=\footnotesize] at (3.0,-.18) {$\Lambda(U_2)$};
  \draw[thick] (5.6,-.26)--(5.6,.26);
  \node[below,font=\footnotesize] at (5.75,-.22) {$\Lambda(U_2+\delta)$};
  \node[font=\footnotesize] at (1.5,.45) {no scores};
  \node[font=\footnotesize] at (4.3,.45) {test fails};
  \node[font=\footnotesize] at (7.4,.45) {test passes};
  \draw[decorate,decoration={brace,mirror,amplitude=5pt}] (3.05,-.8)--(9.2,-.8);
  \node[font=\footnotesize,align=center] at (6.1,-1.45) {still a fresh Poisson process of rate one:\\ the next point is at an exponential distance};
  \draw[decorate,decoration={brace,mirror,amplitude=5pt}] (0,-.8)--(2.95,-.8);
  \node[font=\footnotesize,align=center] at (1.5,-1.45) {known from\\ the choice of $x_2$};
 \end{scope}
\end{tikzpicture}
\caption{The conditioning in \eqref{eq:12}, shown at $i=2$. Gray marks what has been revealed. Left: the ray after two choices. If a rival disagrees at the root, thick edges are in $M$ and dashed edges in $N$, but the ray is located without using $N$. The lists above $x_2$ and the value $U_2$ have been revealed. Right: this fixes the first point of the transformed scores at $x_2$. The next point is still at an independent exponential distance. The test fails if it lands before $\Lambda(U_2+\delta)$.}
\label{fig:reveal}
\end{figure}

Under $\mathcal Q$, the child scores at the top vertex form a Poisson process with cumulative intensity $\Lambda$. Their images under $\Lambda$ form a Poisson process of rate one on $(0,\infty)$. Its second point exceeds its first by an exponential variable of mean one, independent of the first point. By Lemma~\ref{lem:selected}, for $i\ge1$ and $\delta>0$,
\begin{equation}\label{eq:12}
 \pr(V_i-U_i\ge\delta\mid\mathcal F_i)
 =\exp\{-[\Lambda(U_i+\delta)-\Lambda(U_i)]\}.
\end{equation}
If $|U_i|\le r$, this is at most some $\rho=\rho(r,\delta)<1$, because $\Lambda$ is continuous and strictly increasing.

\lead{Why the rival stays out of the conditioning.} Suppose we also knew that $M$ and $N$ disagree at the root and that $g_o\ge\delta$. Could we still use the bound $\rho$ when $|U_i|\le r$? No: by \eqref{eq:11} every even step would pass with probability one. This information concerns the whole future of the path, including lists not yet revealed. We therefore keep the rival out of $\mathcal F_i$ and use it only to bound from below the unconditional probability of passing many tests.

\subsection{Infinitely many first failures}
\begin{proof}[Proof of Proposition~\ref{prop:unique}]
Suppose $N(o)\ne M(o)$ with positive probability. Since $g_o>0$, there are $\delta>0$ and $r<\infty$ such that
\[
 \theta=\pr\big(N(o)\ne M(o),\ g_o\ge\delta,\ |a_o|\le r\big)>0 .
\]
Moving the root along $M$ and then along $N$ preserves the joint law. The event $\{N(o)\ne M(o),\,g_o\ge\delta\}$ holds at the new root if and only if it holds at the old one. After $j$ double moves from $x_0$, on this event, the root is at $x_{2j}$. Hence for every $j\ge1$,
\begin{equation*}
 \pr\big(N(o)\ne M(o),\ g_o\ge\delta,\ |a_{x_{2j}}|\le r\big)=\theta .
\end{equation*}

Now return to the ray, which is defined without $N$. Let $E_j$ be the event that $V_i-U_i\ge\delta$ for each $i=2,4,\ldots,2j$, and let $E_0$ be certain. The event $E_{j-1}\cap\{|U_{2j}|\le r\}$ is determined by $\mathcal F_{2j}$. By \eqref{eq:11} it contains the event in the last display, so its probability is at least $\theta$. By \eqref{eq:12}, the test at $x_{2j}$ then fails with conditional probability at least $1-\rho$. So
\[
 \pr(E_{j-1}\setminus E_j)\ge(1-\rho)\,\theta\qquad(j\ge1).
\]
The events $E_{j-1}\setminus E_j$ say that the first failure occurs at step $2j$. They are disjoint, and infinitely many disjoint events cannot each have probability at least $(1-\rho)\theta>0$. This contradiction shows that $N=M$ at the root, and hence everywhere by invariance.

For the last claim, sample two copies of $M$ independently given the lengths and types. Each is an invariant perfect matching of cost $c_\alpha$. Join one of them to the message tree of the other. They agree at the root almost surely. A random choice from a countable set that agrees with an independent copy of itself is deterministic, here given the rooted tree of lengths and types.
\end{proof}

In particular, $c_\alpha$ is the minimum over invariant perfect
matchings on a tree whose law involves only $\alpha$. No choice of
message law can change this minimum. Nor can it change the law of
$G$: each such construction gives the limit in Theorem~\ref{thm:C}
for the same sequence of matrices, for instance with
$F(x)=x^\alpha$ on $[0,1]$.

\section{Back to finite matrices}\label{sec:10}

We transfer the tree results to $X$. View the rows and columns as the $2n$ vertices of a bipartite graph with edge lengths $X_e$, and root it at a uniformly chosen vertex. The expected length of the matched edge at the root is the expected cost of the assignment divided by $n$.

\begin{lemma}[Limits of assignments]\label{lem:extract}
Let $\pi_n$ be random assignments with $\E\cost_X(\pi_n)\le Kn$. Every sequence of $n$ has a subsequence along which the rooted graph, with lengths, types and the pairs of $\pi_n$ marked, converges in law on every bounded neighborhood to the typed limiting tree with an invariant perfect matching $N$. Moreover $\E\,\xi_{o,N(o)}\le\liminf\frac1n\E\cost_X(\pi_n)$ along the subsequence. The same holds jointly for two assignments.
\end{lemma}
\begin{proof}
\emph{Lengths.} Fix a depth and a cutoff $\ell$, and explore from the root along edges of length at most $\ell$. By (ii) in Section~\ref{sec:2}, the numbers of new edges with lengths in disjoint intervals converge to independent Poisson variables with the intensities of the tree. The expected size of the explored part is bounded, so its size is tight. Given a bound on the size, a vertex is met twice with probability $O(1/n)$. This gives convergence to the tree of lengths and types.

\emph{Marks.} A finite neighborhood has finitely many possible markings. A diagonal subsequence therefore converges for all integer cutoffs and depths. The limits are consistent, because the tree almost surely has no edge of length exactly $\ell$. In the finite graph the sum over all roots and oriented edges is symmetric under reversal, so invariance holds exactly there. It passes to the limit for bounded continuous local functions of edges of length at most $\ell$. The numbers of such edges at the root have bounded second moments, and hence are uniformly integrable. These functions determine the measures in question, so the limit is invariant.

\emph{No match is lost.} By Markov's inequality, the matched edge at the root is longer than $\ell$ with probability at most $K/\ell$. So the root has a partner in the limit almost surely, and never more than one. By invariance the same is true at every vertex. Truncate the length of the matched edge at $\ell$, pass to the limit, and let $\ell\to\infty$ to get the bound on the cost.
\end{proof}

\begin{lemma}\label{lem:value}
$\E C_0/n\to c_\alpha$.
\end{lemma}
\begin{proof}
\emph{Lower bound.} Lemma~\ref{lem:completion} applied to the empty assignment ($r=n$) gives $\E C_0=O(n)$, since $C_0\le nB$ on the exceptional event. Then $\liminf\E C_0/n\ge c_\alpha$ by Lemma~\ref{lem:extract} and Proposition~\ref{prop:tree}.

\emph{Upper bound.} By Proposition~\ref{prop:unique}, the partner of the root in $M$ is a function of the tree of lengths and types. Consider the rule that reports the rank of the partner in the order of lengths if the matched edge has length at most $\ell$, and reports nothing otherwise. For any $\eta>0$ it agrees, with probability at least $1-\eta$, with a rule that looks only at a neighborhood of bounded depth and bounded edge lengths. Indeed, discard a tail of large ranks, then approximate each remaining decision by finite unions of neighborhood events with rational length endpoints. These events generate the information in the tree and have null boundaries because lengths have continuous laws. Resolve overlaps in rank order and reject missing ranks or edges longer than $\ell$. The total error can be made smaller than $\eta$. Apply it at every row and column of the finite graph, with ties among lengths broken by label, and keep the pairs in which both ends propose each other.

We bound the unmatched fraction and the cost on the tree first. By invariance, the rule errs at $M(o)$ with probability at most $\eta$ as well. So the root is left unmatched with probability at most $\pr(\xi_{o,M(o)}>\ell)+2\eta$. A kept edge that is not the edge of $M$ at the root has length at most $\ell$ and requires an error at the root. So the mean length of the kept edge is at most $c_\alpha+\ell\eta$. These bounds pass to the finite graph in the limit, using one more layer to test whether a proposal is mutual. By invariance, the events used by the rule also have null boundaries at the neighbors of the root.

Complete the kept pairs by Lemma~\ref{lem:completion}. If a fraction $v$ of the rows is unmatched, the added cost is at most $Kn\,v\log^q(\ep/v)$. The factor $v\log^q(\ep/v)$ is bounded and extends continuously by zero at zero. Off the good event the cost is at most $nB$. Let $n\to\infty$, then $\eta\to0$, then $\ell\to\infty$. The expected unmatched fraction tends to zero, and $\limsup\E C_0/n\le c_\alpha$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:stability}]
Let $\pi$ and $\pi'$ have expected costs at most $\E C_0+o(n)$. Given any sequence of $n$, take the subsequence of Lemma~\ref{lem:extract} for the pair. The two limiting matchings have expected cost at most $c_\alpha$ at the root by Lemma~\ref{lem:value}, and at least $c_\alpha$ by Proposition~\ref{prop:tree}. Join the pair to the message tree. By Proposition~\ref{prop:unique} both equal $M$. So the probability that $\pi$ and $\pi'$ give the root different partners, both at distance at most $\ell$, tends to zero. A partner at distance more than $\ell$ has probability $O(1/\ell)$. Let $\ell\to\infty$. The probability that the partners of a uniform root differ is $\E|\pi\setminus\pi'|/n$.
\end{proof}

\begin{proposition}\label{prop:limits}
$C_0/n\to c_\alpha$ in $L^1$. For every bounded continuous $f$, $\frac1n\sum_{e\in\sigma_0}f(X_e)\to\E f(Z)$ in probability, where $Z=\xi_{o,M(o)}$ has mean $c_\alpha$.
\end{proposition}
\begin{proof}
Resampling one row of $X$ changes $C_0$ by at most $B$, since the old assignment can be kept. By the Efron--Stein inequality $\Var C_0\le nB^2$. With Lemma~\ref{lem:value} this gives the first claim. For the second, choose two independent uniform roots. Their neighborhoods meet with vanishing probability, so the lengths around them converge jointly to two independent trees. In any joint limit with the pairs of $\sigma_0$ marked, each matching is $M$, a function of its own tree, by Proposition~\ref{prop:unique}. So the two matched lengths are independent in the limit, with the law of $Z$. Long edges are truncated as before. Hence the mean of the empirical average converges to $\E f(Z)$ and its variance tends to zero.
\end{proof}

\section{The original matrix and its expectations}\label{sec:11}

\subsection{Removing the cutoff}
Consider the event that Lemma~\ref{lem:completion} holds with every cell retained and that $C_0\ge cn$, for a small fixed $c>0$. The second condition fails with exponentially small probability, because the row minima of $X$ exceed one independently with probability $(1-F(s_n))^n\to\ep^{-1}$. On this event, Corollary~\ref{cor:cheap} shows that every optimum of $X$, under any set of bans contained in one matching, uses only prices below $B$. Those prices equal $W_e/s_n$, and capping never raises a price. So $X$ and $W/s_n$ have the same minima and the same sets of optima under all such bans.

Let $\sigma_0=\sigma$ if $\sigma$ minimizes the cost in $X$, and otherwise let $\sigma_0$ be any minimizer. Use the same random order of rows for both. On the event, $C_n=s_nC_0$, $D_j=s_nD^X_j$ and $A_j=s_nA^X_j$ for every $j$. The results for $X$ in Sections~\ref{sec:4} and~\ref{sec:6} now give Theorems~\ref{thm:A}--\ref{thm:C} in probability. For the ratio in Theorem~\ref{thm:B} use $C_0\ge cn$. For Theorem~\ref{thm:C}, condition on $W$ and the tie-breaking randomness as in Section~\ref{sec:6}. The exceptional event has small probability, hence small conditional probability given the matrix, outside a set of matrices of small probability.

\subsection{Convergence in \texorpdfstring{$L^1$}{L1}}
On the same event, Sections~\ref{sec:4} and~\ref{sec:6} control the normalized errors in mean. For the ratio, write $D_k/(pC_n)=(D^X_k/k)/(C_0/n)$ and use $C_0/n\ge c$ to bound its error by $c^{-1}(|D^X_k/k-c_\alpha/\alpha|+|C_0/n-c_\alpha|/\alpha)$. It remains to control the exceptional event. Suppose $\E W_e^r<\infty$ for some $r>0$. We show that all normalized quantities have second moments bounded by a fixed power of $n$.

\emph{Upper bound for costs.} Choose an integer $m$ with $4/m<r$. The $n$ cyclic shifts of the identity are disjoint assignments. For large $n$ take $m$ disjoint batches of $k+1$ of them. In each batch some assignment avoids all $k$ failed pairs. Let $w_j$ be the largest price in batch $j$. Then every minimum in the definitions of $C_n$, $D_j$ and $\Delta_{e_j}$, for $j\le k$, is at most $n\min_jw_j$. The batches are independent, so
\[
 \E\min_jw_j^4\le\prod_{j=1}^m\E w_j^{4/m}\le\big(n^2\,\E W_e^{4/m}\big)^m .
\]

\emph{Lower bound for the original cost.} Fix an integer $l$ with $4/l<\alpha/2$. Let $m_1,\ldots,m_l$ be the minima of the first $l$ rows. Then $C_n\ge(m_1\cdots m_l)^{1/l}$, and by (iii) in Section~\ref{sec:2},
\[
 \E C_n^{-4}\le\prod_{i=1}^l\E m_i^{-4/l}\le\big(n\,\E W_e^{-4/l}\big)^l<\infty .
\]
There are at most $n$ terms in $A_k$. Also $1/p\le n$, and $1/s_n$ is polynomially bounded. Cauchy--Schwarz gives second moments of polynomial size for all normalized quantities in Theorems~\ref{thm:A} and~\ref{thm:B}. Take $a_*$ in Lemma~\ref{lem:completion} large enough to beat this power and apply Cauchy--Schwarz once more. The exceptional event contributes $o(1)$ in mean. This completes the proof of the three theorems.\qed

\subsection{Some positive moment is necessary for the means}
Suppose that $\E W_e^r=\infty$ for every $r>0$. Then for every $n\ge2$ and $1\le k\le n$, both $\E D_k$ and $\E[D_k/(pC_n)]$ are infinite. To see this, let $w$ be the minimum of the $n-1$ off-diagonal prices in row one. If $\E w$ were finite, then $\pr(W_e>t)^{n-1}\le\E w/t$ would give $W_e$ a positive moment. So $\E w=\infty$. Independently of $w$, with positive probability every diagonal price is at most a fixed $a>0$. If also $w>na$, every optimum uses the cell $(1,1)$, and $C_n\le na$. That pair is among the first $k$ failures with probability $k/n$, and then $D_k\ge w-na$. This concerns the means only. The limits in probability need no moment, and we do not claim that a moment is necessary for the error in Theorem~\ref{thm:A}.

\section*{What is not settled}
Theorem~\ref{thm:A} measures the error of the running total. Errors of opposite sign may cancel inside it, so on a growing list it does not bound the sum of the errors of the individual quotes. The proofs give no rate of convergence. They need the failed fraction to tend to zero. The case of a positive limiting fraction remains open here.

\section*{Disclosure}
Generative AI assisted with proof development, checking, writing and figures. No human review or priority claim is asserted. An optional script enumerates small matrices to check the finite identities behind Sections~\ref{sec:2}--\ref{sec:6}. No computation is used in the proofs.

\end{document}